\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.09in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Mapping degrees to the Heisenberg manifold and undecidability of three-manifold domination},pdfauthor={Xuyang Peng}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sq}[1]{\mathcal S(#1)}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\Hh}{S^1\times S^2}
\newcommand{\GH}[3]{\href{https://github.com/Dugongue/MathProofs/blob/#1/#2}{#3}}
\title{Mapping degrees to the Heisenberg manifold and\\
undecidability of three-manifold domination}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Let $Y$ be the circle bundle of Euler number one over the two-torus.
The mapping degree sets of closed hyperbolic three-manifolds into $Y$
are exactly the computably enumerable subsets of $\Z$ containing zero
and closed under multiplication by squares. One fixed free abelian
first homology group suffices. For every $d>0$, deciding whether
degree $d$ occurs is computably enumerable complete, even for
hyperbolic sources with the same integral cohomology ring and degree
sets agreeing away from $d$. This answers Wang's question on
$d$-domination. We also construct a single closed hyperbolic
three-manifold for which Liu's cumulative count of dominated targets
has no infinite computably enumerable subset of its graph.
Both undecidability results use classical integer Diophantine
representation. The full classification uses in addition Bhargava
and Burungale's Diophantine definition of $\Z$ in $\Q$.
\end{abstract}

\section{Introduction}

For closed connected oriented three-manifolds put
\[
 D(M,N)=\{\deg f:f\colon M\longrightarrow N\text{ continuous}\}.
\]
Wang asked whether one can decide, given $M$ and $N$, if $M$ admits a
map of degree $\pm d$ to $N$, singling out $d=1$
\cite[Question~1.1]{Wang}. Two finiteness problems accompanied the
question. For each source and each $d>0$, the possible targets form a
finite list up to homeomorphism \cite[Corollary~1.3]{Liu}. In the other
direction, Derbez, Sun and Wang \cite[Theorem~1.2]{DSW} characterized
the targets for which some source has infinitely many mapping degrees.
We fix a target in this latter class.

Write $Y_e$ for the oriented principal circle bundle over $T^2$ of Euler
number $e\ge 1$, and $Y=Y_1$. We use finite oriented triangulations as
inputs. Write $\N=\{0,1,\ldots\}$. Completeness for computably
enumerable (c.e.) sets uses computable many-one reductions, with
outputs in the stated class of inputs.

\begin{theorem}\label{thm:fixed}
Fix $e,d\ge 1$ and put $S_d=\{d j^2:j\in\Z\}$. For any c.e.\ set
$K\subseteq\N$ there is a computable family of closed hyperbolic
three-manifolds $M_n$ with isomorphic oriented integral cohomology
rings such that
\[
 D(M_n,Y_e)=
 \begin{cases}
 S_d & \text{if } n\in K,\\
 S_d\setminus\{d\} & \text{if } n\notin K .
 \end{cases}
\]
The torsion subgroup of $H_1(M_n)$ is $(\Z/e\Z)^d$. In particular
the sources have torsion-free homology for the target $Y$.
\end{theorem}

Taking $K$ c.e.-complete answers Wang's question negatively for
every $d$. Both absolute degree $d$ and the signed version asked by
Duan and Wang \cite[Section~1]{DW} are c.e.-complete in dimension three. Even the full list of targets of absolute
degree one cannot be computed uniformly, since homeomorphism of closed
three-manifolds is decidable \cite[Theorem~1.1]{Kup}.

Liu \cite[Question~7.2]{Liu} asked about computing, for all sufficiently
large $d$, the number
\[
 \tau_M(d)=\#\{N\text{ up to homeomorphism}:
             \exists j\in D(M,N),\ 0<|j|\le d\}.
\]
Here the targets are closed, connected and orientable, with orientations
forgotten. This question fixes the source and counts cumulatively.
For the source below, no algorithm can even compute the counts on
an infinite sequence of its own choosing.

\begin{theorem}\label{thm:count}
There exists a closed hyperbolic three-manifold $X$ with torsion-free
homology for which $D(X,Y)$ is c.e.-complete and the graph of
$\tau_X$ contains no infinite c.e.\ subset. The function $\tau_X$
has Turing degree $\mathbf 0'$.
\end{theorem}

For the realization problem of Neofytidis, Wang and Wang
\cite[Problem~1.1]{NWW}, fixing the target imposes at least one
additional condition. A map can be followed by any self-map of the
target. For $Y_e$ the self-degrees are precisely the squares
\cite[Theorem~1.3]{SWWZ}. Write
\[
 \sq{A}=\{0\}\cup\{k^2 t:k\in\Z,\ t\in A\}.
\]

\begin{theorem}\label{thm:all}
Fix $e\ge 1$. For $B\subseteq\Z$ the following are equivalent.
\begin{enumerate}
\item $B=D(M,Y_e)$ for a closed connected oriented three-manifold $M$.
\item $B$ is c.e.\ and $B=\sq{B}$.
\item $B=D(M,Y_e)$ for a closed hyperbolic three-manifold $M$.
\end{enumerate}
More precisely, from an index enumerating any $A\subseteq\Z$ one
can compute such a hyperbolic $M$ with $D(M,Y_e)=\sq{A}$.
For fixed $e$ the first homology group can be held fixed, free abelian
when $e=1$. On this same $M$, each degree in the set can be realized
by a map surjective on fundamental groups.
\end{theorem}

For example, the problem of whether \emph{some} nonzero degree occurs
is c.e.-complete already for maps from closed hyperbolic three-manifolds
to $Y$. Apply Theorem~\ref{thm:all} to an enumeration which outputs $1$
if a given machine halts and otherwise outputs nothing. The two possible
degree sets are $\{0\}$ and the full set of squares.

\paragraph{Related work.}
L\"oh and Uschold \cite[Proposition~A.1]{LU} proved that every
mapping degree set is c.e. Costoya, Mu\~noz and Viruel
\cite[Theorem~A]{CMV} realized every finite set containing zero in
dimension three, with both manifolds allowed to vary. For infinite
sets, the circle bundle constructions of Neofytidis, Sun, Tian, Wang
and Wang \cite[Theorem~1.2]{NSTWW} include a computation for
fiber-preserving maps. Here the source can be hyperbolic and the
target is fixed throughout the realization problem.

Ganz \cite[Theorem~10.13 and Corollary~10.14]{Ganz} established
undecidability for fixed and for unspecified nonzero degrees with
higher-dimensional products of spheres as targets. His Theorem~10.15
realizes symmetric or one-signed c.e.\ sets containing zero in
dimension eight. His construction there encodes equations in two
prescribed cup products on a three-manifold and uses a torus bundle
over a product to recover the degree. Two subsequent manuscripts
\cite{Ten,Nine} give fixed targets in dimensions ten and nine for
all c.e.\ sets containing zero. The ten-dimensional construction
adds signed squares by connected sum and imposes group relations
by surgery. The research note \cite[Sections~2 and~4]{Plucker}
describes powers of minors for free nilpotent targets, points out
the effect of witness denominators and suggests testing for square
factors in the degree. For products of at least three two-spheres,
\cite{Spheres} obtains a classification with closure under all
integer multiples.

The closest three-dimensional result is the marked extension
problem in \cite{Marked}. There the source is fixed and hyperbolic,
the target is $Y$, and two specified commutators must map to given
powers of the fiber. Their exponents fix a determinant and an input
integer. We use the same encoding of arithmetic by a vanishing cup
product. In the domination problem no loop images are prescribed.
The main topological step here is to prescribe the degree as a
function of the two classes subject to that cup product constraint
(Proposition~\ref{prop:form}).

\paragraph{Proof outline.}
In dimension three, a map to $Y$ is specified on the base by a pair
of integral one-classes whose product must vanish. The degree depends
only on the pair, yet the cohomology ring of the source leaves room
to vary that degree. We exploit this freedom twice. First we double
a realization of a triple cup form, identifying the two first homology
groups by negation. The triple products add and the degrees cancel.
Then copies of $Y$ with either orientation contribute selected squares
of minors without changing the triple products. A lifting argument
across the surgery trace makes these computations exact.

Two columns of the resulting integer matrix give a reference frame.
Its determinant $k$ accounts for a factor $k^2$ in the degree.
Each frame coordinate has denominator dividing both columns.
For Theorem~\ref{thm:fixed} we vary a single minor. A unit value
forces $|k|=1$ and fixes the input. For
Theorem~\ref{thm:count} we arrange that $|k|>1$ excludes squarefree
degrees. A
lens space summand in the target isolates one squarefree degree inside
a cumulative count. To realize all of $\sq{A}$ we use
Bhargava and Burungale \cite{BB} to define $A$ over $\Q$ and clear
the witness denominators separately, keeping the reference determinant
equal to one for every requested value.

\section{Pairs of classes and mapping degree}\label{sec:pairs}

Throughout, three-manifolds are closed, connected and oriented unless
otherwise specified. All homology and cohomology groups have integral coefficients unless
indicated otherwise. Give $Y_e$ the base and fiber orientation and let
$\pi\colon Y_e\to T^2$ be the projection. Write $u,v$ for the positive
coordinate basis in $H^1(T^2)$, so the Euler class is $e\,u\smile v$.
The \emph{pair} of $F\colon P\to Y_e$ is
$(a,b)=((\pi F)^*u,(\pi F)^*v)$.

\begin{lemma}\label{lem:pair}
A pair occurs precisely when $e\,a\smile b=0$. All maps with that pair
have the same degree $\delta_P(a,b)$, and
$\delta_P(-a,-b)=\delta_P(a,b)$.
\end{lemma}

\begin{proof}
A pair gives a map to $T^2=K(\Z^2,1)$ up to homotopy. A lift is a
section of the pullback bundle, so the Euler class gives the criterion.
Lift a homotopy of base maps to compare two lifts over a single map
$g$. They then differ by the action of a map $h\colon P\to S^1$.

Take a two-form $\Omega$ of integral one on $T^2$ and a connection
one-form $\theta$ of fiber integral one on $Y_e$. The form
$\pi^*\Omega\wedge\theta$ has integral one. Twisting by $h$ adds
$h^*\eta$ to the pullback of $\theta$, where $\eta$ is the normalized
invariant form on $S^1$. The change of degree is
$\int_P g^*\Omega\wedge h^*\eta=0$, since $g^*\Omega$ is exact over
the reals. One can smooth the first lift and $h$ before taking their
product. Finally the torus map $-I$ preserves the Euler class, so it
lifts to a bundle automorphism of degree one. Postcomposition negates
the pair.
\end{proof}

The bundle sequence shows that $Y_e$ is aspherical, since both the
base and the fiber are aspherical. On fundamental groups it gives
a central extension of $\Z^2$ by the
infinite cyclic fiber group. With lifts $x,y$ of the coordinate loops
and a fiber generator $z$, the relations are $[x,y]=z^{\pm e}$ and
$[x,z]=[y,z]=1$. Indeed the base two-cell attaches along a commutator and
the section obstruction on that cell is $e$. Thus
\[
 H_1(Y_e)=\Z x\oplus\Z y\oplus(\Z/e\Z)z .
\]
In particular all one-classes come from the base and all their
products are killed by $e$, since $\pi^*(e\,u\smile v)=0$.

For $i,j\in H_1(P)$ and a pair $a,b$ set
\[
 w_i=(a(i),b(i))\tr,\qquad [i,j]=\det(w_i,w_j).
\]
We use brackets for minors from here on. Every pair on $Y_e$ occurs,
and
\begin{equation}\label{eq:self}
 \delta_{Y_e}(a,b)=[x,y]^2 .
\end{equation}
Indeed the torus endomorphism with columns $w_x,w_y$ and determinant
$k$ pulls the bundle back to one with Euler number $ke$. Extending
the structure group of $Y_e$ through $\lambda\mapsto\lambda^k$ gives
the same Euler number. A bundle isomorphism therefore supplies a map
covering the endomorphism, of degree $k$ on fibers and hence of
total degree $k^2$. Lemma~\ref{lem:pair} proves the formula.

\begin{lemma}\label{lem:hyp}
From a triangulated $P$ one can compute a closed hyperbolic
three-manifold $X$ and a degree-one integral homology equivalence
$f\colon X\to P$. For any such $f$ we have
$D(X,Y_e)=D(P,Y_e)$.
\end{lemma}

\begin{proof}
The existence statement is Kawauchi's theorem in the form recorded by
Cochran and Masters \cite[Proposition~1.3]{CM}. It also follows from
Auckly, Kim, Melvin and Ruberman \cite[Theorem~A]{AKMR} with trivial
group action. In the latter formulation an invertible homology
cobordism from $P$ to $X$ embeds as the first part of $P\times I$.
Restrict projection to $X$ and use the homology isomorphisms from
the two ends of the cobordism.

Enumerate closed oriented triangulated three-manifolds, recognize
hyperbolicity by computational geometrization
\cite[Theorem~5.4]{Kup}, and dovetail searches for simplicial maps
from iterated barycentric subdivisions to $P$. Degree and the
homology isomorphisms are decidable on chains. Simplicial approximation
and existence give termination.

Pullback identifies the pairs on the two manifolds and preserves and
reflects the lifting condition. Each occurring pair on $X$ thus has a
representative factoring through $f$. Its degree is unchanged by
precomposition with $f$, so Lemma~\ref{lem:pair} gives equality.
\end{proof}

\section{Prescribing the equations and the degree}\label{sec:real}

Put $\bar H_1(P)=H_1(P)/\Tor H_1(P)$ and
$t_P(a,b,c)=\pair{a\smile b\smile c}{[P]}$. If $e$ kills
$\Tor H_1(P)$, then
\begin{equation}\label{eq:test}
 e\,a\smile b=0 \quad\Longleftrightarrow\quad t_P(a,b,-)=0.
\end{equation}
In fact, the test on the right says that the Poincar\'e dual of
$a\smile b$ is torsion.

\subsection{Surgery on independent classes}

\begin{lemma}\label{lem:surgery}
Let $P$ have a framed link whose oriented components $C_1,\ldots,C_s$
project to part of a basis of $\bar H_1(P)$. Write $Q$ for the result
of integral surgery and $W$ for its trace, with
$\partial W=Q\sqcup(-P)$. Then
\[
 H_1(Q)\xrightarrow{\ \cong\ } H_1(W)
   =H_1(P)/\langle [C_1],\ldots,[C_s]\rangle .
\]
Under this identification $H^1(Q)$ is the annihilator of the attaching
classes in $H^1(P)$. For two such classes $a,b$, the Poincar\'e dual
of their product on $Q$ is the image of the Poincar\'e dual of their
product on $P$. In particular $t_Q$ is the restriction of $t_P$.

If a map $P\to Y_e$ has both entries of its pair in this annihilator,
there is a map $Q\to Y_e$ with the corresponding pair and the same
degree.
\end{lemma}

\begin{proof}
Relative to either boundary the trace has just $s$ two-handles. On
the $P$ side the relative boundary sends the basis of $H_2(W,P)$
to the attaching classes, giving the quotient and an isomorphism
$H_2(P)\to H_2(W)$. On the $Q$ side we need surjectivity of
\[
 H_2(W)\longrightarrow H_2(W,Q)
       \cong H^2(W,P)\cong\operatorname{Hom}(H_2(W,P),\Z).
\]
For a two-cycle from $P$ the coordinates are its intersection numbers
with the attaching curves, up to choices of signs. To see this,
push the cycle into the collar and extend the handle cores to $P$
by cylinders on those curves. The numbers can be chosen arbitrarily
by duality on $P$ and the basis assumption. Exactness gives the
claimed isomorphism on $H_1$. The common extensions of $a,b$ to $W$
have a cup product whose cap product with $[W,\partial W]$ has
boundary the difference of the two dual classes. This proves the
product assertion, including its torsion part.

Now let $F$ be the given map. Each attaching loop maps trivially to
$\pi_1(T^2)$, so its image in $\pi_1(Y_e)$ is a power $z^{m_j}$,
independent of the paths to the loops by centrality. Choose a class
in $H^1(P)$ taking value $-m_j$ on $[C_j]$ for all $j$. Twisting by
a circle map in this class adds precisely these fiber exponents,
since the circle action on fundamental groups multiplies by the
central fiber element. By Lemma~\ref{lem:pair} this leaves the
degree unchanged. The twisted map kills the attaching loops, hence
extends over the trace by the relative two-cell model for the handles.
Restriction to $Q$ gives the required pair, and the two degrees agree
by the boundary formula.
\end{proof}

\subsection{Cancellation and addition}

Let $L$ be a based free abelian group of finite rank and
$\Phi\in\bigwedge^3 L$, viewed as an alternating form on $L^*$.
Fix $m$ pairs $u_j,v_j\in L$ and signs $\epsilon_j\in\{1,-1\}$.
Repetitions are allowed.

\begin{proposition}\label{prop:form}
One can effectively realize a closed oriented three-manifold $P$ with
\[
 H_1(P)=L\oplus(\Z/e\Z)^m,\qquad t_P=2\Phi,
\]
such that the occurring pairs are exactly
$a,b\in L^*$ with $\Phi(a,b,-)=0$ and for these pairs
\begin{equation}\label{eq:output}
 \delta_P(a,b)=\sum_{j=1}^m\epsilon_j [u_j,v_j]^2 .
\end{equation}
The same holds with $P$ hyperbolic. For fixed $L,\Phi,m$ and signs,
the oriented integral cohomology ring is unchanged when the vectors
$u_j,v_j$ are changed by elements of $eL$.
\end{proposition}

\begin{proof}
Start with a manifold $B$ with $H_1(B)=L$ and $t_B=\Phi$, as in
Sullivan's realization theorem \cite[assertion~(i)]{Sullivan}.
We recall the construction by primitive surgeries given in
\cite{Marked}. Start with $S^3$, add one $\Hh$ for each basis element
of $L$ and form the connected sum with one signed three-torus for
each term in a signed elementary wedge expansion of $\Phi$.
On each torus identify the three coordinate generators in homology
with the corresponding basis elements by surgery on their differences.
These differences extend to a basis, as each has its own new coordinate.
Lemma~\ref{lem:surgery} applies. Triple products add under the pinch
to the wedge of the summands, giving $\Phi$ on the surviving lattice.

Use the connected sum
\[
 P_0=B\ \#\ (-B)\ \#\ (\epsilon_1Y_e)\ \#\ \cdots\ \#\ (\epsilon_mY_e).
\]
In the second copy of $L$ identify each generator with the negative
of the corresponding first generator. Identify $x_j,y_j$ from the
$j$th bundle with $u_j,v_j$ in the first copy of $L$. Do this in
a single surgery by taking as attaching classes the differences
between generators and their prescribed images. Their projections
again extend to a basis. The quotient is $L$ with one surviving
cyclic fiber summand for each bundle.

A class $a$ on the result restricts, via the trace, to $a,-a$ on
the first two summands and takes values $a(u_j),a(v_j)$ on $x_j,y_j$.
The first two contributions to the triple form are
\[
 t_B(a,b,c)-t_B(-a,-b,-c)=2\Phi(a,b,c).
\]
The bundles contribute zero. Thus \eqref{eq:test} gives exactly the
stated condition on pairs.

Take a pair satisfying that condition. On $B$ it occurs by
\eqref{eq:test}. Use a realizing map on $B$ and the same map followed
by the lift of $-I$ on the oppositely oriented copy. The two degrees
cancel. On the bundle summands use the maps of \eqref{eq:self}.
After matching basepoints by homotopy, pinch to the wedge to obtain
a map on $P_0$ whose degree is the sum in \eqref{eq:output}. Its
pair annihilates all attaching classes. Lemma~\ref{lem:surgery}
transports the map, and Lemma~\ref{lem:pair} makes this the only
degree for that pair. We have needed extension across the trace in
just one direction.

For the ring assertion, identify $H^2$ with $H_1$ by duality. The
free component of the product of one-classes is determined by
$2\Phi$. The two copies of $B$ contribute no torsion, and the $j$th
bundle contributes the image of
\[
 [u_j,v_j]\,\operatorname{PD}_{\epsilon_jY_e}
                      (\pi^*(u\smile v)).
\]
This depends only on the indicated residues modulo $e$ by
Lemma~\ref{lem:surgery}. Products in degrees one and two are given
by evaluation, completing the ring calculation.
Lemma~\ref{lem:hyp} preserves all these data, since the pullback
is a ring isomorphism preserving the orientation class.
\end{proof}

\paragraph{Effectivity of the surgeries.}
A triangulation of $Y_e$ with the given generators can be fixed
in advance, for instance by gluing a solid torus to the product of
a punctured torus with a circle with clutching number $e$. Form
connected sums by deleting open tetrahedra and identifying boundary
spheres with opposite orientations after subdivision. To realize an
attaching list, enumerate polygonal loops in the tetrahedra with
rational breakpoints, checking disjoint embeddedness by linear
intersection tests and the homology classes in a common subdivision.
General position for curves in dimension three gives a link, and
small rational perturbations within the faces containing the
breakpoints suffice. Take disjoint closed regular neighborhoods
in a subdivision. They are solid tori. For the new solid torus on
each boundary enumerate subdivided simplicial boundary identifications
of the required orientation until the meridian maps to a generator
in the homology of the \emph{old} solid torus. This gives a framed
longitude, and any such longitude works. The search terminates
because a longitude extends to a basis of the boundary homology
and a torus basis change is realized by a PL homeomorphism.
Subdivisions can use rational vertices by small perturbations inside
the respective faces, and boundary subdivisions extend by coning.
All homology markings in the trace are computable by integer linear
algebra.

\section{Arithmetic in a pair of one-classes}\label{sec:arithmetic}

Duchin, Liang and Shapiro \cite[Theorem~4]{DLS} encode integer
multiplication by commutators in the Heisenberg group. See also
Gray and Levine \cite[Theorem~A]{GL} for systems of equations in
Seifert groups. The equations below and the alternating form in
Lemma~\ref{lem:arithmetic} are the ones used for marked extension
in \cite[the table preceding (4) and equation (4)]{Marked}.
We keep the determinant of the two reference columns arbitrary
and track the denominators this allows.

Consider a finite system in variables $t_i$ consisting of integral
affine linear equations and equations $t_it_j=t_\ell$. Introducing
intermediate values puts any polynomial system over $\Z$ in this
form, over either $\Z$ or $\Q$. Let $L_0$ have basis
\[
 r,s,\quad p_i,q_i\quad (i\text{ ranging over the variables}).
\]
Write $k=[r,s]$ and $h_i=[p_i,s]$. Impose the following linear
equations on minors:
\begin{align}
 [r,p_i]=0,\qquad [q_i,s]&=0,\qquad h_i=[r,q_i]
                                      &&\text{for each }i, \label{eq:axes}\\
 c_0 k+\sum_i c_i h_i&=0
                        &&\text{for }c_0+\sum_i c_it_i=0, \label{eq:linear}\\
 [p_i,q_j]&=h_\ell       &&\text{for }t_i t_j=t_\ell .\label{eq:mult}
\end{align}

\begin{lemma}\label{lem:arithmetic}
The column assignments satisfying
\eqref{eq:axes}--\eqref{eq:mult} are exactly the restrictions of
occurring pairs in Proposition~\ref{prop:form} for an effectively
constructed $L\supseteq L_0$ and $\Phi$. The choice is independent
of the list of squares in \eqref{eq:output}.
\begin{enumerate}
\item If $k=0$, all $h_i$ vanish.
\item If $k\ne 0$, there is a rational solution of the given system
with $w_{p_i}=t_i w_r$, $w_{q_i}=t_i w_s$ and $h_i=k t_i$.
The least common positive denominator $g$ of all $t_i$ satisfies
$g^2\mid k$.
\item Every integral solution occurs with $k=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For each equation indexed by $\alpha$, bring all terms to the left
and replace each $[i,j]$ by $i\wedge j$ to get
$R_\alpha\in\bigwedge^2 L_0$. Set
\[
 L=L_0\oplus\bigoplus_\alpha \Z z_\alpha,\qquad
 \Phi=\sum_\alpha R_\alpha\wedge z_\alpha.
\]
Testing $\Phi(a,b,-)$ on $z_\alpha^*$ recovers precisely the specified
equation, regardless of the new columns. Conversely, extend both
covectors by zero on the $z_\alpha$. Then
$\Phi(a,b,c)=\sum_\alpha R_\alpha(a,b)c(z_\alpha)$ vanishes for all
$c$ whenever the equations hold.

If $w_r=0$, the last equality in \eqref{eq:axes} gives $h_i=0$.
If $w_r\ne 0$ and $k=0$, both $w_s$ and $w_{p_i}$ lie on its
rational line. This proves the first assertion. When $k\ne 0$, the
first two equations in \eqref{eq:axes} place the columns on the
respective axes. The third equates their scalar coefficients. Dividing
\eqref{eq:linear} and \eqref{eq:mult} by $k$ now gives the system.
The reduced denominator of each $t_i$ divides every entry of
\emph{both} $w_r$ and $w_s$, since both scaled columns are integral.
Consequently $g$ divides both columns and $g^2$ divides $k$.
For integral solutions take the standard ordered basis as the two
reference columns.
\end{proof}

\subsection{A fixed degree and a fixed cohomology ring}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
We encode membership in $K$ by a linear expression which takes
a unit value exactly at the desired input. Compare the affine
expression in \cite[Eq.~(19)]{Six} and the omission of just the two
unit restriction degrees in \cite[Theorem~10.2]{Six}, for maps from
a fixed six-manifold to $S^2$ with a varying marked sphere. Here
we will vary the homology identifications in the surgery, keeping
them fixed modulo $e$.

By the Davis--Putnam--Robinson--Matiyasevich theorem (DPRM,
see \cite[Theorem~8.3]{LF}), choose one system whose integral
solutions project in three variables $(a_0,a_1,a_2)$ onto
\[
 \{(1,t,1):t\in K\}\ \cup\ \{(j,0,0):j\ge 2\}.
\]
Natural variables can be expressed as sums of four integer squares.
Use the same form of Lemma~\ref{lem:arithmetic} for every input $n$.
Put $c=3e$. In Proposition~\ref{prop:form} take $d$ positive copies
of the pair
\[
 (p_{a_0}+c p_{a_1}-cn p_{a_2},\ s).
\]
The oriented integral cohomology ring is fixed by the congruence
of these vectors modulo $e$. The degree is $dJ^2$ with
\[
 J=h_{a_0}+c h_{a_1}-cn h_{a_2}.
\]
The second set of triples gives every $J=j\ge 2$ with $k=1$.
The constant map gives zero. If $n\in K$, the triple $(1,n,1)$
gives $J=1$ with $k=1$.

Conversely suppose $|J|=1$. Then $k\ne 0$ by
Lemma~\ref{lem:arithmetic}. For the resulting rational solution
write $J=k(a_0+c a_1-cn a_2)$. Since the $g a_i$ are integral,
$k/g$ divides $J$. But $g^2\mid k$, so $|k/g|=1$ forces $g=1$
and $|k|=1$. All variables are integral. The second set of triples
is excluded, and the first gives $|1+c(t-n)|=1$ with $t\in K$.
As $c\ge 3$, this forces $t=n$, as required.

Finally, simplicial approximation lets us enumerate positive instances
by searching subdivisions for maps and computing degrees on top homology.
\end{proof}

\subsection{Squarefree degrees}

Write $\mathcal F$ for the nonzero signed squarefree integers, including
$\pm1$. The following part of the construction needs only DPRM.

\begin{proposition}\label{prop:squarefree}
For each c.e.\ $A\subseteq\Z$ one can effectively construct a closed
three-manifold $P$ with free first homology such that
\[
 \sq{A}\subseteq D(P,Y),\qquad
 D(P,Y)\cap\mathcal F=A\cap\mathcal F .
\]
\end{proposition}

\begin{proof}
Use a system whose integral solutions project onto $A$ in variable
$t$. To treat signed integers, apply DPRM to
$\{(u,v)\in\N^2:u-v\in A\}$ and put $t=u-v$.
We use the signed-square idea of \cite[Section~5]{Ten}.
Three squares suffice. Adjoin
\begin{equation}\label{eq:sign}
 t=(x+1)^2-x^2+y^2=2x+1+y^2 .
\end{equation}
Every integer $t$ is retained, by taking $y=0$ for odd $t$ and
$y=1$ for even $t$. Use Lemma~\ref{lem:arithmetic} for the expanded
system. In \eqref{eq:output} choose the pairs $(p_x+r,s)$,
$(p_x,s)$ and $(p_y,s)$ with signs $+,-,+$. When $k=0$ the degree
is zero. Otherwise it is
\begin{equation}\label{eq:kt}
 (h_x+k)^2-h_x^2+h_y^2=k^2t .
\end{equation}
Every integral output occurs with $k=1$, proving the inclusion
after postcomposition.

Suppose the degree is squarefree. It is an integral multiple of
$k^2/g$, since $t$ itself is among the variables. For any prime
$\ell\mid k$, put $a=v_\ell(k)\ge 1$. Then
\[
 v_\ell(k^2/g)\ \ge\ 2a-\lfloor a/2\rfloor\ \ge\ 2.
\]
Thus $|k|=1$, the solution is integral, and the degree equals
$t\in A$.
\end{proof}

\section{Counting dominated targets}\label{sec:count}

A count of targets with $0<|\deg|\le d$ would reveal the whole finite
list by enumeration. To extract information about a single degree
from this list we vary the target, keeping the source fixed.

\begin{lemma}\label{lem:lens}
Given a closed three-manifold $P$ with free first homology, there is
a closed hyperbolic three-manifold $X$ with free first homology such that
$D(X,Y)=D(P,Y)$ and, simultaneously for every $m\ge 2$,
\begin{equation}\label{eq:lens}
 D(X,Y\# L(m,1))=D(P,Y)\cap m\Z .
\end{equation}
\end{lemma}

\begin{proof}
Write $H=\Hh$. First form $P'=P\# H\# H$.
A map from a connected sum to the aspherical manifold $Y$ is
homotopic to one factoring through the pinch to the wedge. Indeed
its restriction to the separating sphere is nullhomotopic, so the
homotopy extension property allows us to collapse that sphere.
Maps $H\to Y$ factor up to homotopy through the circle, since $Y$
is aspherical and $\pi_1(H)=\Z$. Hence $D(P',Y)=D(P,Y)$.
Each degree is realized on $P'$ by a map surjective on $\pi_1$:
use the two extra circles for the generators $x,y$ of $\pi_1Y$.
This use of extra $\Hh$ summands in gluing maps is discussed in
\cite[after Lemma~3.11]{Neo}.

Apply Lemma~\ref{lem:hyp} to $P'\# H$ and write $f\colon X\to P'\# H$
for the resulting degree-one map. The same pinch argument gives
$D(X,Y)=D(P,Y)$. If $j\in D(P,Y)\cap m\Z$ is nonzero, take a
$\pi_1$-surjective degree-$j$ map $P'\to Y$. There is also a
$\pi_1$-surjective degree-$j$ map $H\to L(m,1)$. Pinch the boundary of a ball
to get $H\vee S^3$, send the first summand around a generator
through $S^1$, and on the sphere use a map of degree $j/m$ followed
by the oriented universal covering. The gluing lemma
\cite[Lemma~3.8]{SWWZ} applies to maps of the same degree between
closed manifolds of dimension at least three, each surjective on
fundamental groups. It gives a map $P'\# H\to Y\# L(m,1)$ of
degree $j$. Precompose with $f$.

For the converse pinch the target onto each summand, preserving
the degree. The first pinch gives membership in $D(P,Y)$.
For any map $g\colon X\to L(m,1)$ the composite
\[
 H^2(L(m,1))\xrightarrow{g^*} H^2(X)
       \xrightarrow{\operatorname{PD}_X} H_1(X)
       \xrightarrow{g_*} H_1(L(m,1))
\]
is zero since $H^2(X)$ is free and the first group is $\Z/m\Z$.
By naturality of cap product this composite is Poincar\'e duality
on the lens space multiplied by $\deg g$. Thus $m\mid\deg g$.
Zero occurs by the constant map.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:count}]
Let $p_0=2,p_1=3,\ldots$ be the primes in order, and $K$ the halting
set. Put
\[
 A=\{p_i q:i\in K,\ q>p_i\text{ prime}\}.
\]
Take $P$ from Proposition~\ref{prop:squarefree} and $X$ from
Lemma~\ref{lem:lens}. Unique factorization and the squarefree
assertion give, for every prime $q>p_i$,
\begin{equation}\label{eq:prime}
 p_i q\in D(X,Y)\ \Longleftrightarrow\ i\in K,
 \qquad -p_i q\notin D(X,Y).
\end{equation}
Taking $q=p_{i+1}$ proves c.e.-completeness of $D(X,Y)$.

Given the correct pair $(d,\tau_X(d))$, dovetail over closed
orientable triangulated targets and simplicial maps from subdivisions
of $X$. Retain targets reached with $0<|\deg|\le d$ and discard
duplicates by Kuperberg's algorithm \cite[Theorem~1.1]{Kup}, testing
both orientations. Stop when the count is reached. This yields the
entire list by Liu's finiteness theorem and simplicial approximation.

Suppose an infinite c.e.\ subset of the graph were available.
On input $i$ wait for a pair in it with $d\ge 2p_i^2$. Put
$b=\lfloor d/(2p_i)\rfloor\ge p_i$. By Bertrand's postulate one
can find a prime $b<q<2b$. Then $m=p_i q$ satisfies
\[
 d/2<m\le d.
\]
The only nonzero multiples of $m$ of absolute value at most $d$
are $\pm m$. By \eqref{eq:lens} and \eqref{eq:prime}, the list
contains $Y\# L(m,1)$ exactly when $i\in K$. The target can be
triangulated effectively by the usual gluing of two solid tori for
the lens space and taking a connected sum. Testing membership decides
$K$, a contradiction.

The same argument computes $K$ from $\tau_X$. Conversely, for any
fixed source the predicate $\tau_X(d)\ge h$ is c.e.\ uniformly in
$d,h$ by the list enumeration. A halting oracle therefore computes
the finite count by searching for the first false inequality.
\end{proof}

\section{Realization of the entire degree set}\label{sec:all}

The construction of Proposition~\ref{prop:squarefree} allows rational
solutions to contribute extra degrees at nonsquarefree integers.
To remove them, we need a system whose rational outputs are prescribed
integers and in which each of these integers has an \emph{integral}
witness. This step and the use of a universal enumeration occur
in the proof of \cite[Section~1]{Spheres}. We give a short variant
in which one plus a sum of squares clears all witness denominators.

\begin{lemma}\label{lem:clear}
Fix an effective enumeration $(A_n)$ of the c.e.\ subsets of $\Z$
by machine indices. There is one polynomial system over $\Z$, with
parameter $n$ and output variable $t$, for which the projections of
both the rational and the integral solutions onto $t$ are $A_n$,
for every $n\in\N$.
\end{lemma}

\begin{proof}
The set $\{(n,t): n\in\N,\ t\in A_n\}$ is c.e.\ in $\Q^2$.
By Bhargava and Burungale \cite[Corollary~1.2(1)]{BB}, fix an
integer polynomial $F(n,t,\mathbf z)$ whose rational zeros project
onto this set. Equivalently, one can use DPRM and their Theorem~A
to constrain all integer variables in a Diophantine representation.
Let $a$ be an upper bound on the degree in the witness variables $\mathbf z$. Use
\[
 H^a F(n,t,\mathbf Z/H)=0,\qquad H=1+\sum_{i=1}^4 b_i^2 ,
\]
where the first expression is expanded as a polynomial. Over $\Q$,
$H$ is positive, so division recovers the original witnesses and
forces $t\in A_n$. Conversely for $t\in A_n$, take any positive
common denominator $H$ for a witnessing tuple. Then
$\mathbf Z=H\mathbf z$ is integral and $H-1$ is a sum of four
integer squares. This gives integral witnesses for the new system.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all}]
Each $D(M,Y_e)$ is c.e.\ by simplicial approximation, contains zero
and is closed under multiplication by squares by \eqref{eq:self}.
It remains to construct the hyperbolic realization of $\sq{A_n}$.

Use Lemma~\ref{lem:clear} and adjoin \eqref{eq:sign}. The parity choice for
$y$ again preserves every integral output. Introduce
intermediate variables once, with a parameter variable constrained
to equal $n$ by one affine equation. Apply Lemma~\ref{lem:arithmetic}
and Proposition~\ref{prop:form} with the same three signed squares as
in Proposition~\ref{prop:squarefree}, now with target $Y_e$.
For $k\ne 0$, formula \eqref{eq:kt} gives $k^2t$ with $t\in A_n$,
even if the normalized witnesses are rational. For $k=0$ the degree
vanishes. Every $t\in A_n$ occurs with $k=1$ by the integral part
of Lemma~\ref{lem:clear}. Postcomposition gives all of $\sq{A_n}$.

Before hyperbolic replacement, add three $\Hh$ summands. As in
Lemma~\ref{lem:lens} they leave the degree set unchanged and can send
their circles to $x,y,z$, making every degree realizable by a map
surjective on $\pi_1$. Apply Lemma~\ref{lem:hyp}. A degree-one map
is surjective on $\pi_1$, since it lifts to the cover corresponding
to its image and that cover must have one sheet by the degree
formula (an infinite-sheeted cover has zero top homology). Thus the
surjectivity assertion persists.

Only the coefficient in the parameter equation varies. The number
of variables and equations, hence the rank of $L$, is fixed. The
resulting first homology is $\Z^{\operatorname{rank}L+3}\oplus
(\Z/e\Z)^3$. Once a defining polynomial for the single universal
relation is fixed, all operations from $n$ to the triangulation
are effective.
\end{proof}

\begin{corollary}
For sources with torsion-free first homology the possible sets
$D(M,Y_e)$ are precisely $e\sq{A}$ for c.e.\ $A\subseteq\Z$.
Hyperbolic sources suffice.
\end{corollary}
\begin{proof}
The fiberwise power map $Y\to Y_e$ over the identity has degree $e$.
On such a source the two lifting tests $a\smile b=0$ and
$e\,a\smile b=0$ agree by duality. Lemma~\ref{lem:pair} therefore
gives $D(M,Y_e)=eD(M,Y)$, and Theorem~\ref{thm:all} applies.
\end{proof}

\end{document}